\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{HTML}{145268}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\hypersetup{pdfauthor={Yan-cheng Lin},pdftitle={A parity criterion for extending primitive hypergeometric Jacobians over curves}}
\begin{document}
\begin{center}
{\small\color{ink} RESEARCH NOTE \quad $\cdot$ \quad PREPRINT \quad $\cdot$ \quad 3 JANUARY 2027}\\[12pt]
{\LARGE\bfseries A parity criterion for extending primitive\\[4pt] hypergeometric Jacobians over curves}\\[9pt]
{\large Yan-cheng Lin}\\[2pt]
{\small Anhui University of Chinese Medicine, China (present affiliation)}\\[2pt]
{\small\href{mailto:lin522026298@outlook.com}{\texttt{lin522026298@outlook.com}}\qquad
\href{https://orcid.org/0009-0000-8474-1268}{ORCID 0009-0000-8474-1268}}
\end{center}
\begin{abstract}
Fix even $n\ge4$ and exponent differences of absolute value $1/n$ at $0,1,\infty$. Let a smooth projective complex curve map to the line with all ramification indices above these points divisible by $n$. We ask when the pulled-back primitive Jacobian can be made to extend by a quadratic twist. The criterion is divisibility of the degree by $2n$. It follows from the full local operator and the parity of its negative signs. We give a twist on the Fermat curve and a degree-$3n$ Belyi map for which no scalar twist works.
\end{abstract}
\section{The family and the result}
Work over $\C$. Write $F_n$ for the smooth projective Fermat curve, $U=\PP^1\setminus\{0,1,\infty\}$, $\beta(u,v)=u^n$ and $F_n^\circ=\beta^{-1}U$. Every point over one of the three omitted values has ramification index $n$. Following \cite[pp.~225--227]{thesis}, set
\[
 c=1+\epsilon_0/n,\qquad a+b=c+\epsilon_1/n,\qquad
 a-b=\epsilon_\infty/n,\quad \epsilon_i\in\{1,-1\}.
\]
Let $N$ be the least common denominator of $a,b,c$, and put
\[
 A=N(1-b),\quad B=N(1+b-c),\quad C=Na,\quad D=2N-A-B-C.
\]
For $z\in U$, take the smooth projective model $X_z$ of
\[
 y^N=x^A(1-x)^B(1-zx)^C.
\]
Write $P_z$ for the identity component of the intersection of the kernels of the norm maps to the Jacobians of the covers of every proper divisor degree. Equivalently, $H_1(P_z,\C)$ is the sum of the primitive eigenspaces for $\tau:y\mapsto\zeta_N y$, where $\zeta_N=\exp(2\pi i/N)$. Indeed, pullback followed by norm is multiplication by the covering degree, and pullback of the norm is the sum over the corresponding subgroup. A character survives in the common kernel precisely when its order is $N$.
\begin{theorem}\label{main}
For even $n\ge4$, at every point over $0,1,\infty$, respectively, the local monodromy of $\beta^*P$ on first homology is $I,I,-I$. No scalar twist on $U$ makes its pullback unramified at all these points. On $F_n^\circ$ the twist of $\beta^*P$ by $\sqrt{1-v}$ acting through inversion extends to an abelian scheme over $F_n$.
\end{theorem}
The general parity criterion is Theorem~\ref{parity}. The quartic example in \cite[p.~12]{quartic} motivates the question. Our statement fixes the map and the three indices. The subsequent odd-prime calculation in \cite[p.~227]{thesis} lies outside its scope.
\newpage
\section{Computing the whole operator}
The numerators of $a,b$ over $2n$ are odd and differ by $2$ up to sign. Their joint denominator is therefore $N=2n$. Direct substitution gives
\[
\begin{aligned}
 A&=n-\epsilon_0-\epsilon_1+\epsilon_\infty,&
 B&=n-\epsilon_0+\epsilon_1-\epsilon_\infty,\\
 C&=n+\epsilon_0+\epsilon_1+\epsilon_\infty,&
 D&=n+\epsilon_0-\epsilon_1-\epsilon_\infty .
\end{aligned}
\]
The multiset is $\{n+3,n-1,n-1,n-1\}$ or $\{n-3,n+1,n+1,n+1\}$. In particular all four exponents lie strictly between $0$ and $N$. The exponent repeated three times is coprime to $N$, so the cover is connected. We allow partial ramification at the fourth point.

\begin{lemma}\label{collision}
Suppose two of four branch points collide simply at $s=0$, with exponents $e,f$ and $e+f\not\equiv0\bmod N$. Assume all four exponents are nonzero modulo $N$. After extraction of a global factor $s^m$ from the right side of the covering equation, assume the remaining equation has unit coefficient at a fixed ordinary exterior point and local form
\[
 Y^N=t^e(t-s)^f H(t,s),\qquad H(0,0)\ne0
\]
with $H$ holomorphic. On each primitive eigenspace first homology splits into two lines. Transport around $s=0$ acts on these lines by the deck transformations $\tau^m$ and $\tau^{m+e+f}$.
\end{lemma}
\begin{proof}
Delete the branch points downstairs and their preimages upstairs. Filling the latter adds relations spanned by puncture loops. Each orbit of such loops is a permutation module with nontrivial stabilizer, since the inertia at each branch point is nontrivial. It has no faithful character, since the stabilizer acts trivially. Thus filling does not change primitive homology.

Separate the colliding pair from the remaining pair by a circle. On a primitive character the lifts of the circle have zero homology in degrees zero and one on this character, since the permutation of sheets around it is $\tau^{e+f}$ and the character is nontrivial there. The Mayer--Vietoris sequence identifies primitive homology with the direct sum of the two pieces, compatibly with transport. Indeed, the moving points stay inside a fixed disk and transport can be chosen to preserve the separating collar. Naturality of the sequence then precludes off-diagonal terms. Each twice-punctured disk retracts to a bouquet of two circles. The rank-one character system has zero $H_0$, so each piece contributes one dimension.

For the normalized equation the exterior is topologically constant up to a deck transformation. Indeed the other two points can be trivialized across $s=0$ and the covering on the exterior away from them extends across the parameter disk. At a fixed regular point a nonvanishing unit has an analytic $N$th root on a sufficiently small disk. Thus the exterior transformation is the identity. In the interior use $t=s r$ on a disk $|r|\le R$ for fixed $R>1$. The omitted collar retracts onto a circle and the smaller disk still contains both punctures. The unit has a single-valued root, leaving $s^{e+f}r^e(r-1)^f$. One turn acts by $\tau^{e+f}$. Restoring $s^m$ contributes $\tau^m$ on both pieces.
\end{proof}
\newpage
\section{The sign and its cancellation}
\begin{proof}[Proof of Theorem~\ref{main}]
The local data for Lemma~\ref{collision} are
\[
\begin{array}{c|c|c|c|r|l}
 z\text{ near}&s&t&(e,f)&m&e+f\\ \hline
 0&z&1/x&(D,C)&0&N+2\epsilon_0\\
 1&1/z-1&x-1&(B,C)&0&N+2\epsilon_1\\
 \infty&1/z&x&(A,C)&-C&N+2\epsilon_\infty
\end{array}
\]
For the first row $(yt^2)^N=t^D(t-1)^B(t-z)^C$. In the second, $1-zx=z(s-t)$ with $z^C$ a unit admitting a holomorphic $N$th root near $1$. In the last,
\[
 y^N=s^{-C}x^A(1-x)^B(s-x)^C .
\]
These charts exhibit the prescribed units and the two remaining points stay distinct. Since $n(e+f)$ is always divisible by $N$, the two transformations coincide after pullback. In the last row $-nC\equiv n\bmod 2n$ because $C$ is odd. Every primitive character sends $\tau^n$ to $-1$. This proves the three scalar formulas. In particular there is no hidden unipotent part.

For a scalar character on $U$, its three multipliers satisfy $\delta_0\delta_1\delta_\infty=1$. Cancellation would force the three $n$th powers to be $1,1,-1$, an impossibility. An abelian scheme over a disk has trivial local monodromy, so the original pullback cannot extend.

In projective coordinates $[U_0:V:W]$ with $v=V/W$, the line $W-V=0$ meets the Fermat curve only at $P_0=[0:1:1]$, with multiplicity $n$. The line $W=0$ meets it transversely at $n$ points. Thus
\[
 \operatorname{div}(1-v)=nP_0-\sum_{\beta(Q)=\infty}Q.
\]
The double cover defined by $\sqrt{1-v}$ is \'etale over $F_n^\circ$. Its signs are precisely those computed above. Twisting by the automorphism $[-1]$ tensors first homology with this sign character, hence kills every local monodromy operator.

For clarity, the last assertion is algebraic. At each missing point of the complex curve, comparison with the finite torsion local systems identifies trivial topological monodromy with trivial inertia on every $\ell$-power torsion group. The residue characteristic is zero. The good reduction criterion for abelian varieties \cite[Th.~1]{st} gives an abelian scheme over the local ring. These models spread to neighborhoods and glue by uniqueness of extension of homomorphisms of abelian schemes over a regular curve.
\end{proof}
The quadratic character is determined by its boundary signs up to an unramified quadratic character of $F_n$. Indeed the quotient of two choices factors through the fundamental group of the compact curve. The character and twist on the Fermat curve are defined over $\Q$. For the extension over the smooth projective curve over $\Q$, one may test inertia after extending the constants to $\C$ at each horizontal point. Indeed the residue extensions in characteristic zero are separable and the geometric punctured strict local disk detects inertia. Alternatively the complex extension descends by uniqueness after spreading and faithfully flat descent. We make no assertion about an integral model at finite primes.
\newpage
\section{A parity test and two different outcomes}
Let $\beta:X\to\PP^1$ now be any finite map of degree $d$ from a smooth connected projective complex curve. Assume that each local degree $m_P$ over $0,1,\infty$ is divisible by $n$. Additional branching elsewhere is allowed. Write $X^\circ=\beta^{-1}U$ and let
\[
 S_-=\{P\in\beta^{-1}(\infty):m_P/n\text{ is odd}\}.
\]
\begin{theorem}\label{parity}
The following are equivalent.
\begin{enumerate}
\item Some rank-one character on $X^\circ$ makes the pulled-back primitive homology unramified at every puncture.
\item Some quadratic twist, possibly trivial, of the pulled-back abelian scheme extends over $X$.
\item $2n\mid d$.
\end{enumerate}
The untwisted family extends precisely when $S_-=\varnothing$.
\end{theorem}
\begin{proof}
The calculation on the preceding page gives $I$ above $0,1$ and $(-1)^{m_P/n}I$ above infinity. A scalar character cancelling these signs must have product one around the punctures, since the remaining factors of the surface relation are commutators. Thus
\[
 0\equiv |S_-|\equiv\sum_{P\mid\infty} m_P/n=d/n\pmod 2.
\]
Conversely suppose $|S_-|$ is even. The line bundle of the reduced divisor $D_-=\sum_{P\in S_-}P$ has a square root $L$. First remove twice a divisor of degree $|S_-|/2$, then use surjectivity of multiplication by two on the complex Jacobian. The canonical section of $\mathcal O(D_-)\simeq L^2$ defines a double cover by taking its square root. When $D_-=0$ take the trivial character. Over $X^\circ$ the resulting sign twist cancels exactly the required operators. The good reduction argument of Theorem~\ref{main} applies. The same argument with no twist gives the last assertion.
\end{proof}
\paragraph{Two examples.}
The Fermat map has degree $n^2$ and Theorem~\ref{main} gives the square root construction explicitly. In contrast, let $X$ be the smooth projective model of
\[
 s^n=\frac{t^2(2t-3)}{(t-1)(2t+1)},\qquad \beta=t^2(3-2t).
\]
The divisor orders at $0,3/2,1,-1/2,\infty$ are $2,1,-1,-1,-1$. A simple zero ensures degree $n$ and connectedness. The local degree over each $t$ is $n/\gcd(n,|\operatorname{ord}_t|)$. Since $\beta-1=-(t-1)^2(2t+1)$ and $\beta'=6t(1-t)$, the composite is Belyi of degree $3n$ with profiles $(n,n,n),(2n,n),(3n)$. Its genus is $(3n-4)/2$ by Riemann--Hurwitz. Only one sign is negative. Even a character on $X^\circ$ cannot repair this pullback.
\newpage
\section{Two checks on the primitive part}
\paragraph{A period detecting the sign.}
With $s=1/z$ initially real in $(0,1)$, lift the segment $[0,s]$ using the positive branch and return along the reverse of its translate by $\tau^n$. At an endpoint of exponent $e$ the $\gcd(e,N)$ points are permuted cyclically. This gcd is odd and divides $n$, so the path closes even when $3\mid n$. The differential $dx/y$ has order $(N-e)/\gcd(e,N)-1$ above each branch point, including infinity by the first chart. It is holomorphic of primitive character. Its period is
\[
 2s^b\int_0^1 r^{-A/N}(1-sr)^{-B/N}(1-r)^{-C/N}\,dr .
\]
The integral extends holomorphically to $|s|<1$ by local uniform domination and is positive at zero. Projection of the cycle to primitive homology preserves the pairing. As $nb$ is a half-integer, one turn upstairs changes the sign. This check alone detects failure of extension. The full calculation is needed to certify cancellation.

\paragraph{The Hodge multiplicities.}
For a unit $j\bmod N$ write $h_j$ for the dimension of holomorphic differentials of character $\zeta_N^{-j}$, and $[\,\cdot\,]_N$ for least nonnegative residue. Then
\[
 h_j=-1+\frac{1}{N}\sum_{e=A,B,C,D}[je]_N .
\]
Indeed a form $f(x)dx/y^j$ requires a zero of order at least $\lfloor je/N\rfloor$ in $f$ at each finite branch point, by taking a local parameter of ramification index $N/\gcd(e,N)$. Each residue is nonzero and divisible by this gcd. After removing these factors, the polynomial degree bound at infinity is $\sum_e[je]_N/N-2$, giving the formula. Since $(n-1)e\equiv n-e\bmod 2n$, the residues for $j=n-1$ are either $2n-3,1,1,1$ or $3,2n-1,2n-1,2n-1$. The conjugate character has complementary residues. Consequently
\[
 \{h_{n-1},h_{n+1}\}=\{0,2\}.
\]
The twist preserves these fibrewise multiplicities. They refer to individual complex embeddings and do not by themselves determine a rank defect over the maximal real subfield.

\paragraph{Why the distinction matters.}
The negative sign is a property of parallel transport, whereas the two multiplicities are properties of a single fibre with its cyclotomic action. A sign twist changes the former and preserves the latter. Both statements concern the specified cyclotomic action.

\paragraph{Scope of the calculation.}
At each collision the difference of the two local exponents has denominator $n$ on a primitive character. Nonprimitive characters can have trivial boundary monodromy in Lemma~\ref{collision}. We do not apply the two-line splitting to the whole Jacobian. Nor do we infer automorphy or a failure of automorphy from the multiplicities alone.

\newpage
\section{Relation to earlier work}
The linear monodromy and Hodge calculations have substantial precedents. See Koike \cite[pp.~113--115]{koike}, the Riemann scheme in Bouw--M\"oller \cite[eq.~(4) of the preprint]{bm}, and the inertia computations in \cite[Appendix A]{motives}. The parity of lifting a projective representation is also classical in related settings \cite[Cor.~11.2.3]{gkm}. Here we use the primitive linear representation itself and a specific divisor on the base. The quartic failure of untwisted extension was already exhibited in \cite{quartic}.

We do not claim priority for the underlying monodromy calculation. The focus is the extension of a specific family and the contrast between two explicit base curves.

\paragraph{Limits.}
All extension criteria refer to the given map, indices and primitive factor. The choice of square root on an arbitrary complex curve need not descend to its field of definition. Changing the map or allowing a further base change can alter the obstruction.

\section*{Reproduction and attribution}
For $n=4$ and $(a,b,c)=(3/8,1/8,3/4)$ one gets $(A,B,C,D)=(7,3,3,3)$. At infinity the two deck exponents are $-3$ and $7$. Multiplying both by four gives $4$ modulo eight. On the quartic Fermat curve the divisor of $1-v$ has four simple poles, whereas the degree-twelve example in Theorem~\ref{parity} has a single point above infinity. The difference in the parity test is already visible in this smallest case.

The \href{https://github.com/lin522026298/levent-alpoge-papers-audit/tree/d6dea6a113777701b4f28223b5a31a7467bef6f5/checks}{accompanying code} uses exact rational arithmetic for the sign choices and modular arithmetic for deck exponents. It is supplementary. None of the proofs requires a finite sample to stand in for a general argument.

\paragraph{Disclosure.} GPT-series agents assisted with proof development, drafting and calculations, including the degree criterion and the obstructed example. Gemini assisted with the review of the source material. The text was generated primarily by AI. The author takes responsibility for the manuscript and code. This work has not received independent human peer review.
\end{document}